\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={A Lean proof of Yong Li's Lieb-Oxford bound and a numerical refinement},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\LO}{C_{\mathrm{LO}}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} A Lean proof of Yong Li's Lieb--Oxford bound\\[4pt]
and a numerical refinement\par}
\vspace{10pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small 20 December 2026}
\end{center}
\begin{abstract}
We give a machine-checked proof of Yong Li's upper bound for the
three-dimensional Lieb--Oxford constant. We adapt Li's argument to
P\'alsson's Lean formalization of screening and closure. The proof
controls the variance of a field indexed by charge, estimates density
oscillations at the particle scale and compares two families of cells.
A rational polynomial bound replaces the solid-angle calculation in
the packing estimate. Keeping the exact oscillation constant and
changing one tangent in the final inequality gives
$\LO\le(9/10-6095/10^{10})(4\pi/3)^{1/3}<1.450791776106$.
This refinement also follows from Li's averaged estimate. We explain
why the formal proof applies the tangents before averaging.
\end{abstract}

\sect{Statement and scope}
Let $P$ be a probability law of $X=(X_1,\ldots,X_N)$ in $(\R^3)^N$,
$N\ge0$ fixed. Assume that its coordinate marginals sum to
$\rho(x)\dd x$ with $\rho\ge0$ integrable. Write
\[
 D=\frac12\iint\frac{\rho(x)\rho(y)}{|x-y|}\dd x\dd y,\qquad
 V_{\rm ee}=\E_P\sum_{i<j}|X_i-X_j|^{-1},\qquad
 I=\int\rho^{4/3}\dd x .
\]
These are nonnegative extended integrals. A collision costs infinity.
We impose no symmetry or independence. The infimum of nonnegative
$C$ for which $D\le V_{\rm ee}+CI$ holds uniformly in $N,P$ is $\LO$
\cite{LO,LLS}. Put $C(d)=(9/10-d)(4\pi/3)^{1/3}$.

\begin{theorem}[Yong Li's bound {\cite[Theorem 1]{Li}}]\label{li}
For every such law, $D\le V_{\rm ee}+C(6/10^7)I$.
In particular $\LO<1.450791791420$.
\end{theorem}
\begin{corollary}[Numerical refinement]\label{ref}
The same inequality holds with $d_*=6095/10^{10}$ in place of
$6/10^7$. Thus $\LO\le C(d_*)<1.450791776106$.
\end{corollary}

Li states the result for $N\ge1$ and $I<\infty$. The other cases
are immediate. We give a common proof of both statements. P\'alsson
\cite{P} proved a strict improvement over the ion-sphere value $C(0)$.
Yong Li's preprint \cite{Li} presents the argument for the larger decrement
in Theorem~\ref{li}. Ye Li's work \cite{YeLi} is a separate result.
The present contribution is the formal proof by an adapted argument
and the small numerical change in Corollary~\ref{ref}. Determining
the sharp constant remains open.

\newpage
\sect{How the three estimates fit together}\label{assembly}
In P\'alsson's coordinates a physical point is $cx$, where
$c=(3/(4\pi))^{1/3}$. Use $\dd\nu=c^3\dd x$ and write $h(x)=\rho(cx)$.
Then $\nu(B_r)=r^3$, $I=\int h^{4/3}\dd\nu$ and the energy difference
in the new coordinates is $c(D-V_{\rm ee})$. We first take a regular
state of finite energy with $N\ge1$. Its density $h$ is positive and
$C^4$, with derivatives of orders zero through four bounded by a
constant times $(1+|x|)^{-8}$. This is the class used in the Lean
archive \cite{Archive}. The printed reduction \cite{P} uses positive
Schwartz densities. The rescaled sites $X_i$ are distinct almost
surely by finiteness of the expected pair cost.

Screening gives a density functional $\mathcal R$ and nonnegative
overlap costs $L_i$ defined in Section~\ref{screening} with
\begin{equation}\label{screen}
 c(D-V_{\rm ee})\le 0.9 I-\mathcal R-\E\sum_i L_i .
\end{equation}
Our task is to show that the two subtracted terms together cost
at least $d_* I$. The geometric reason is that sites with nearly
constant surrounding density cannot all lie sufficiently far apart.
A close neighbour forces an overlap. Deviations from the constant
density comparison are controlled by $\mathcal R$.

Set $s_x=h(x)^{-1/3}$, $s_i=s_{X_i}$ and $w_i=1/s_i$.
Let $r_i$ be the smaller of $s_i$ and half the distance to the
closest other site, with $r_i=s_i$ for a single site. Write
\[
 b_i=\tfrac13(1-(r_i/s_i)^3),\qquad
 \tau=\tfrac47,\quad \eta=(7\tau^3-3\tau^7)/4=\tfrac{256624}{823543},
 \quad V(B)=\tfrac{105B^4}{4\eta}.
\]
The functions $p,\delta\ge0$ below measure local density errors.
Sections~\ref{directed} and~\ref{tail} define them. The following
form of Li's three estimates is useful for integration against $P$.

\begin{proposition}\label{three}
For the regular densities above there are $j,k\ge0$ with
$j+k\le\mathcal R$ such that, writing
$A=4.4V(17/5)+2V(5/2)$, we have
\begin{equation}\label{density}
 \int h^{4/3}p\dd\nu\le V(5/4)j,\qquad
 \int h^{4/3}\delta\dd\nu\le0.008 I+Aj+64000k .
\end{equation}
For each configuration of distinct sites there exist $C_i$ with
$\sum_i C_i\le I$ and
\begin{align}
 C_i&\ge w_i\left((1-3b_i)/0.78-\sqrt{3p(X_i)}\right),\label{pack}\\
 s_i L_i&\ge\tfrac{27}{256}(b_i-\delta(X_i))_+^4 .\label{cap}
\end{align}
\end{proposition}

Here $j,k$ are Li's two Jensen deficits multiplied by $I$. We keep
the estimates in this form to avoid dividing by a density integral.
We bound $\sum_i C_i$ by $I$ for each configuration before taking
expectations. We also eliminate the $b_i$ before using the marginal
identity. Consequently the auxiliary cells
and the neighbour chosen to prove \eqref{cap} need no measurable
selection. We give the details of this step in Section~\ref{finish}.

\newpage
\sect{Screening and the charge variable}\label{screening}
Write $Q_r(y)=\int_{B_r(y)}h\dd\nu$. For $0<s<1$ let
$R_s=R_s(y)$ solve $Q_{R_s}(y)=s$, and let $q_s=1/R_s$.
Write $\bar h_s$ for the spherical mean at this radius,
$T=|\nabla R_s|^2$, $X=q_s^3/\bar h_s$ and
\[
 B(s)=\frac49\int_0^\infty\!\int
 [Q_r^2-(Q_r-s)_+^2]\dd\nu\,\frac{\dd r}{r^5},\qquad
 D_0(s)= I-s^{-2/3}B(s).
\]
Here $X$ is a scalar field. With $f(s)=(s^{-2/3}-1)/2$, a probability
density on $(0,1)$, define the $L^2(\nu;\R^3)$ field and deficit
\begin{align*}
 Z(s)&=\tfrac23\nabla_y\int_0^\infty\min(Q_r(y),s)\,\frac{\dd r}{r^2},
 & J&=\tfrac98\int_0^1(1-a^4)D_0(a^3)\dd a,\\
 \var_f Z&=\int_0^1\|Z(s)\|_2^2 f(s)\dd s-
 \left\|\int_0^1 Z(s)f(s)\dd s\right\|_2^2,
 &\mathcal R&=J-\tfrac38\var_f Z .
\end{align*}

For $g(u)=(1-\tfrac32u^{1/3}+\tfrac12u)\ind_{\{u<1\}}$ put
$\phi_i(y)=g(Q_{|y-X_i|}(y))/|y-X_i|$ away from the pole.
Let $W_i$ be the cell where $\phi_i$ is largest, using the first
index on ties and assigning poles to their own sites. Set
\[
 H(y)=\int_0^1 f(s)\bar h_s(y)(1-T(s,y))\dd s,\qquad
 L_i=\int_{W_i^c}\left(H\phi_i+\tfrac16|\nabla\phi_i|^2\right)\dd\nu .
\]
This retains the full nonnegative overlap in P\'alsson's screening
estimate \cite[Supplement, Lemmas S1--S4]{P}. Before the variance
term, the one-particle contribution satisfies
$\tfrac32\int_0^1(fB+f^2m_0)\dd s\le\tfrac32\int_0^1(f+f^2)B\dd s
=0.9I-J$ by $m_0\le B$ below and $s=a^3$. Adding
$\tfrac38\var_f Z$ and dropping the nonnegative remaining field
energy gives \eqref{screen}.

\begin{lemma}[Li's variance comparison {\cite[\S2]{Li}}]\label{variance}
$\displaystyle \mathcal R\ge\tfrac98\int_0^\tau(1-a^4)D_0(a^3)\dd a$.
\end{lemma}
\begin{proof}
We record the analytic inputs from \cite{P} to specify what the
formalization reuses. Put $m_l=\int q_s^4(1-T)X^{l-2}\dd\nu$
and $A_4=\int q_s^4\dd\nu$. Then $0\le T<1$ and
\begin{gather*}
 m_0\le B\le I s^{2/3},\qquad B'=\tfrac23m_1,\qquad
 B''=-\tfrac29 A_4,\qquad
 A_4'=-\tfrac43\int q_s^4X\dd\nu,\qquad Z'=\tfrac23\nabla q_s .
\end{gather*}
Derivatives used under an integral may equivalently be taken through
the corresponding increment identities on compact charge intervals.
Define
\[
 U=A_4-2m_1/s+B/s^2,\qquad
 E=s\int q_s^4X\dd\nu-3m_1/s+2B/s^2 .
\]
\newpage
With $b=\sqrt T$ and $x=sX$ introduce
\[
 d=b^2+(1-b^2)(1-1/x)^2,\quad
 e=b^2x+(1-b^2)(1-1/x)^2(x+2).
\]
The integrals of $q_s^4d,q_s^4e$ differ from $U,E$ by the
nonnegative additions $(B-m_0)/s^2,2(B-m_0)/s^2$, respectively,
needed to obtain $U,E$. In particular $U\ge\|\nabla q_s\|_2^2$.
Differentiation yields
\[
 \tfrac23U-sU'=\tfrac43E,\qquad
 (s^2D_0')'=\tfrac29s^{4/3}U,\qquad
 D_0(s)\ge\tfrac29\int_0^s t^{1/3}(1-t/s)U(t)\dd t .
\]
For the last inequality, $0\le sB'\le B$ by concavity and monotonicity,
so $s^2D_0'\to0$ as $s\downarrow0$. Integrate twice, discarding
$D_0$ at the lower cutoff by nonnegativity and passing to the limit.

For $s<t$, take $u=|\nabla q_t|/q_s^2\le1$.
For $\epsilon=0.29$ and $\lambda=0.16$ we claim
\begin{equation}\label{scalar}
 bu-\epsilon u^2\le (1-\epsilon)d+\lambda e .
\end{equation}
Here is the square completion used in \code{LiVariance.scalar}.
The left side is at most $25b^2/29$, and at most $b-0.29$ if
$b\ge0.58$. Set $y=1/x-1$. The right side equals
$(0.71+0.16x)b^2+(1-b^2)(1.03+0.16x)y^2$.
For $x\ge1$ the first term suffices. If $x<1$, then $1-x\le y$.
For $b\le b_0<1$ a lower bound is therefore
\[
 0.87b^2-0.16 b_0 b y+1.03(1-b_0^2)y^2
 \ \ge\left(0.87-\frac{(0.16 b_0)^2}{4.12(1-b_0^2)}\right)b^2 .
\]
For $b_0=0.72$ this exceeds or equals $25b^2/29$.
For $0.72<b\le0.82$ take $b_0=0.82$ to obtain at least
$0.85b^2\ge b-0.29$. For $b>0.82$ and $x\ge1/2$ use
$0.79b^2\ge b-0.29$. If $x<1/2$, $y^2\ge1$ gives at least
$0.71$.

After multiplying \eqref{scalar} by $q_s^4$ and integrating, we get
$\av{\nabla q_s,\nabla q_t}\le(1-\epsilon)U(s)+\epsilon U(t)+\lambda E(s)$.
Put $F(s)=\int_0^s f=\tfrac32s^{1/3}-\tfrac12s$, $M(s)=\int_0^s F$ and
\[
 A_1=2F(1/8-s+M),\qquad A_2=2(1-F)M,\qquad
 K=(1-\epsilon)A_1+\epsilon A_2 .
\]
On $0<a<b<1$ integrate the cross bound over $a<s<t<b$.
Since $Z'=\tfrac23\nabla q_s$ this gives
\[
 \tfrac98\|Z(b)-Z(a)\|_2^2\le
 \int_a^b\!\big[(b-s)((1-\epsilon)U(s)+\lambda E(s))
       +(s-a)\epsilon U(s)\big]\dd s .
\]
Average over two independent charges of density $f$, counting both
orders. The mean square increment is $2\var_f Z$. Tonelli applied
to the nonnegative majorant gives the kernel $2F(s)(1-F(t))$ for
$s<t$. Integrating in $t$ or $s$ gives $A_1$ or $A_2$, hence
\begin{equation}\label{cov}
 \tfrac94\var_f Z\le\int_0^1(K U+\lambda A_1 E)\dd s .
\end{equation}

\newpage
The ratio $U(s)/s^{2/3}$ decreases. On $[\alpha,\beta]\subset(0,1)$
use the measure with density $\tfrac43s^{-5/3}E(s)$ there and
an atom of mass $U(\beta)/\beta^{2/3}$ at $\beta$. Its upper tail
multiplied by $s^{2/3}$ agrees with $U$ on the interval and is bounded
by $U$ elsewhere. A unit mass at $z^3$ thus contributes the layer
$s^{2/3}\ind_{\{s\le z^3\}}$. Its contribution to the lower bound
for $D_0(a^3)$ is $m^6(3-2m^3/a^3)/27$, with $m=\min(a,z)$.
The required comparison for this layer is $P(z)\ge0$, where
\begin{align*}
 P(z)={}&\tfrac14\int_\tau^1 (1-a^4)m^6(3-2m^3/a^3)\dd a\\
 &-\int_0^{z^3}K(s)s^{2/3}\dd s-\tfrac34\lambda z^5 A_1(z^3).
\end{align*}
For clarity, splitting at $a=z$ when $z>\tau$ and setting $s=y^3$
in the second integral gives a rational polynomial on each interval.
For $\sum_{i=0}^n c_i u^i$ its Bernstein coefficients are
$\sum_{i\le l}c_i\binom li/\binom ni$ for $0\le l\le n$. The minima
are as follows \cite[Appendix A]{Li}.
\[
\begin{array}{cccc}
\toprule
 \text{polynomial}&z& n &\text{minimum}\\
\midrule
 P(z)/z^6 &\tau u&8&13137/5378240\\
 P(z)&\tau+(1-\tau)u&14&10470966581/696019013536000\\
\bottomrule
\end{array}
\]
Indeed, the basis functions are nonnegative on $[0,1]$.
Integrate the comparison against the cutoff measure. The atom adds
a nonnegative term on the cost side. Tonelli's theorem bounds the
right side of \eqref{cov} restricted to $[\alpha,\beta]$ by
$\tfrac{27}4\int_\tau^1(1-a^4)D_0(a^3)\dd a$.
Exhaust $(0,1)$ and divide by six. This also covers total mass one,
without a charge derivative at $s=1$.
\end{proof}

\sect{Two ways to lose equality in Jensen's inequality}\label{directed}
For a scale $t>0$ let $u_t=\min(t^3h,1)$ and let $\mathcal A$ average
on the ball of radius $at$ about the evaluation point. Define
\[
 K_v=\mathcal A(u_t^2)-(\mathcal A u_t)^2,\qquad
 K_t=(1-\mathcal A u_t)^2-(1-\mathcal A(t^3h))_+^2 .
\]
Both are nonnegative. Let $j,k$ be their respective integrals with
measure $\tfrac12(1-a^4)\dd a\,\dd t\,\dd\nu/t^5$ on
$(0,\tau)\times(0,\infty)\times\R^3$. The first cost detects
variation below the cutoff. The second detects excess above it in
a ball that still has room below it.

To see that $j+k\le\mathcal R$, set $G_s(u)=u^2-(u-s)_+^2$.
Splitting the integral at $r^3h=s$ gives
$\tfrac49\int_0^\infty G_s(r^3h)\dd r/r^5=s^{2/3}h^{4/3}$.
By Tonelli, averaging $G_s(r^3h)$ over $B_r$ preserves its spatial
integral. Subtract $G_s(Q_r)$ locally before integrating.
The affine part of $G_s(u)=(s-u)_+^2+2su-s^2$ cancels there.
Taking $s=a^3$ and $r=at$ leaves
$\int(K_v+K_t)\dd\nu\,\dd t/t^5=\tfrac94 D_0(a^3)$.
Lemma~\ref{variance} gives the claim.

\newpage
\subsection*{Directed differences}
For $B\ge5/4$ put $z_x(u)=h(x+s_x u)/h(x)$ and
\[
 P_B^\pm(x)=\int_{|u|<B}
 \big[\min(z_x(u),B^3/|u|^3)-1\big]_\pm^2\frac{\dd\nu(u)}{|u|},
 \qquad p=P_{5/4}^- .
\]
Here $[v]_\pm=\max(\pm v,0)$. Li's factor of two in the following
estimate comes from a symmetry that is lost upon restricting scales.
\begin{lemma}[{\cite[Lemma 3]{Li}}]\label{osc}
For either choice of sign, $\int h^{4/3}P_B^\pm\dd\nu\le V(B)j$.
\end{lemma}
\begin{proof}
The radial multipliers for the uniform unit sphere and ball are
$\sinc z=\sin(z)/z$ and $W(z)=3(\sin z-z\cos z)/z^3$, continued at
zero. For $z\ge0$ write
\[
 M_\tau(z)=\tfrac12\int_0^\tau(1-a^4)(1-W(az)^2)\dd a .
\]
The needed scalar estimate is
\begin{equation}\label{mult}
 2(1-\sinc(Bz))\le\tfrac{35}{2\eta}B^2 M_\tau(z).
\end{equation}
Take $q=\min(z,2.7)$. For $0\le a\le\tau$,
$1-W(az)^2\ge(aq)^2/5-3(aq)^4/175$.
Indeed, at $aq$ this follows by applying
$\cos x\le1-x^2/2+x^4/24$ to the difference of two independent
ball coordinates, whose second and fourth moments are $2/5,72/175$.
These follow from the single-coordinate density $3(1-x^2)/4$ on
$[-1,1]$. Up to $\pi$, $W$ is positive and decreasing by radial
integration of $\sinc$. Beyond $\pi$ its absolute value is at most
$3(1+\pi)/\pi^3<W(2.7\tau)$, by $W(u)\ge1-u^2/10$ at $u=2.7\tau$.
Integration gives $M_\tau(z)\ge(2\eta/105)q^2(1-q^2/25)$.
For $v=Bz\le27/8$, $q=z$ and
$2(1-\sinc v)\le v^2(1-v^2/20+v^4/840)/3$ by Taylor expansion.
Use $(1/20-(27/8)^2/840)(5/4)^2>1/25$.
Otherwise $\sinc v\ge-1/v>-1/3$. Since $Bq\ge27/8$,
$(Bq)^2(1-q^2/25)/3>8/3$
bounds the left side. This proves \eqref{mult}.

Apply Plancherel to $u_t$, which lies in both $L^1$ and $L^2$
since $0\le u_t\le\min(1,t^3h)$. With $z=t$ times angular frequency,
$M_\tau$ is the multiplier of the integrated variance. Thus, for
uniform probability $\dd\omega$ on the unit sphere,
\[
 \int_0^\infty\!\!\iint |u_t(x+Bt\omega)-u_t(x)|^2
 \dd\omega\dd\nu(x)\frac{\dd t}{t^5}\le\tfrac{35}{2\eta}B^2 j .
\]
Exchanging endpoints and replacing $\omega$ by $-\omega$ shows that
each sign receives half the integral. Now restrict to $t\le s_x$.
For $r=Bt/s_x$ the difference is
$(r/B)^3(\min(z_x(r\omega),B^3/r^3)-1)$.
Since $\dd\nu=3r^2\dd r\dd\omega$, the restricted integral for one
sign equals $(3B^2)^{-1}\int h^{4/3}P_B^\pm\dd\nu$.
\end{proof}

\newpage
\sect{The mass missed by truncation}\label{tail}
Fix $B=17/5$, $Z_+=\sqrt{P_B^+}$, $Z_-=\sqrt{P_{5/2}^-}$, and put
\begin{align*}
 e_x&=\min\left(\tfrac34,\int_{|u|<2}(z_x(u)-(B/2)^3)_+\dd\nu(u)\right),\\
 \delta(x)&=\min(1/3,0.366 Z_+(x)+4e_x/9)+2Z_-(x)^2 .
\end{align*}
We give the details of the finite bound in \cite[Lemma 4 and
Appendix B]{Li} because it determines the coefficient $64000$.
For $2/B\le\theta\le1$, $0<a<\tau$ let $s=s_x$, $t=\theta s$ and
$T_{\theta,a}(x)=s^{-3}\int_{B_{(B-a)t}(x)}K_t(y)\dd\nu(y)$.
Then
\begin{equation}\label{exchange}
 \int h^{4/3}\iint
 \frac{(1-a^4)T_{\theta,a}}{2\theta^8(B-a)^3}
 \dd a\dd\theta\dd\nu\le k .
\end{equation}
Indeed $s^{-7}\theta^{-8}\dd\theta=t^{-8}\dd t$, and at fixed $y,t,a$
the admissible $x$ occupy at most $((B-a)t)^3$ in volume.

On the integration ball for $y$, $B_{at}(y)\subset B_{Bt}(x)$.
In the coordinates of $x$ the truncation level there is at least
$\theta^{-3}$. Cauchy--Schwarz with weight $1/|u|$ thus gives
\[
 \gamma=1-\mathcal A u_t(y)
 \ge1-\theta^3-\theta^2\sqrt{B/a^3}\,Z_+(x).
\]
In fact the positive deviation of $u_t$ above $\theta^3$ is at most
$\theta^3[\min(z_x,B^3/|u|^3)-1]_+$, and $|u|\le B\theta$.
On $B_{2s}(x)$ scale $(h-(B/2)^3 h(x))_+$ down proportionally to a
density $\xi$ of mass $e_x$, extended by zero outside. Use $\xi=0$
if $e_x=0$. Since $h(x)s^3=1$ and $\theta\ge2/B$, we have
$p_0=t^3\mathcal A\xi(y)\le\mathcal A(t^3h-u_t)(y)$ and
$p_0\le3/(4a^3)$. For each $l\in[0,1]$ we have
\[
 K_t\ge\gamma^2-(\gamma-p_0)_+^2
 \ge p_0[2l\gamma-3l^2/(4a^3)]_+ .
\]
This follows by maximizing $2l\gamma p_0-l^2p_0^2$.

Write $f_c(\theta,a)$ for the fraction of a ball of radius $v=a\theta$
inside a ball of radius $u=(B-a)\theta$ when their centres are two
units apart. Fubini and monotonicity in the distance give
$s^{-3}\int_{B_{(B-a)t}(x)}p_0\dd\nu\ge e_x\theta^3 f_c(\theta,a)$.
Consequently \eqref{exchange} gives
$\int h^{4/3}e_x\mathcal F(Z_+)\dd\nu\le k$, where
\begin{align*}
 \mathcal F(z)=\iint &\frac{(1-a^4)f_c(\theta,a)}
 {2\theta^5(B-a)^3}\\[-2pt]
 &{}\times\max_{0\le l\le1}
 [2l(1-\theta^3-\theta^2\sqrt{B/a^3}\,z)-3l^2/(4a^3)]\dd a\dd\theta .
\end{align*}
The integration ranges are those of \eqref{exchange}. It suffices
throughout to take any prescribed $l$ on each rectangle and use the
positive part of the resulting expression.

\newpage
\subsection*{A reproducible lower sum}
For $u-v\ge2$ the fraction $f_c$ equals one. Otherwise, in the
range $u+v\ge2$ under consideration, adding the volumes of two
spherical caps gives
\[
 f_c=\frac{(u+v-2)^2(4+4(u+v)-3(u-v)^2)}{32v^3}.
\]
Increasing $\theta$ moves the centres closer after rescaling both
radii. Slices parallel to their connecting line show the overlap
can only increase. Decreasing $a$ also increases the fraction. A
point sampled in the smaller ball using fixed unit-ball coordinates
moves at most as far as the larger radius increases.

Drop the nonnegative contribution for $a<9/50$.
Partition $[2/B,1]\times[9/50,\tau]$ into $96$ equal intervals on
each axis. For every rectangle $[t,T]\times[a,b]$ use
\begin{align*}
 q&=\frac{(T-t)(b-a)(1-b^4)f_c(t,b)}{2T^5(B-a)^3},
 & G&=1-T^3,\qquad H=\frac3{4a^3},\\
 M&=T^2\frac{1+\lfloor10^{12}\sqrt{B/a^3}\rfloor}{10^{12}},
 & l&=(G-0.24M)_+/H .
\end{align*}
Here $l\le1$ because $H>1$. For $z\ge0$ the rectangle contributes
at least $ql(2G-Hl-2Mz)$. This is automatic when the bracket is
negative. Otherwise use the indicated lower bound on the weight and
the upper bounds $H,M$. The rectangle sums are
\[
 \sum\lfloor10^{15}ql(2G-Hl)\rfloor=15260826731,\qquad
 \sum\lceil10^{15}\,2qlM\rceil=53903994420 .
\]
All entries use integer arithmetic, with the square root obtained by
taking the integer square root of $\lfloor10^{24}B/a^3\rfloor$.
The kernel evaluates the $9216$ terms in \code{LiMass.Grid.check96}.
By nonnegativity, $\mathcal F(z)\ge10^{-6}(15.25-54z)_+$.

Finally, for $e,z\ge0$,
\[
 \min(1/3,0.366 z+4e/9)\le0.008+4.4z^2+64000e\mathcal F(z).
\]
At $e=0$ complete the square. For $0.366 z<1/3$ it remains to
check the breakpoint $e=\tfrac94(1/3-0.366 z)$ by linearity. The
right side minus $1/3$ is then bounded below by
\[
 0.008+4.4z^2+\tfrac94(0.976-3.456z)(1/3-0.366z)-1/3>0
\]
by another square completion. Integrating with $e=e_x$, $z=Z_+(x)$
and applying Lemma~\ref{osc} to both signs now proves
\eqref{density}. This isolates the finite arithmetic from the
integral estimates that make it relevant.

\newpage
\sect{Packing at the local density scale}
The radii of Section~\ref{assembly} obey
$|X_i-X_j|\ge2\max(r_i,r_j)$ for $i\ne j$.
With $R=\sqrt{3/2}$ take the strict weighted cells
\[
 D_i=\left\{y\in\overline B_{Rr_i}(X_i):
 \frac{|y-X_i|}{r_i}<\frac{|y-X_j|}{r_j}\ \text{for all } j\ne i\right\}.
\]
They are disjoint. We prove $\nu(D_i)\ge r_i^3/0.78$ by Li's
adaptation of the simplex argument of Rogers \cite{Rogers,Li}.
We need only the rational bound on the volume fraction.

\paragraph{Supporting planes.}
Translate and scale so that $X_i=0$, $r_i=1$. For another site
$du$, $|u|=1$, of relative radius $a$, set
\[
 H=\begin{cases}
 d/(1+a)&a\le1,\\
 (d^2+(1-a^2)R^2)/(2d)&a>1 .
 \end{cases}
\]
Then $H\ge1$ by $d\ge2\max(1,a)$. Within the closed ball of
radius $R$, $y\cdot u<H$ implies $a|y|<|y-du|$. For $a\le1$ use
the triangle inequality if $|y|<H$ and otherwise substitute
$|y|^2\ge H^2$ in $d^2+(1-a^2)|y|^2$. For $a>1$ substitute $R^2$
as an upper bound.

A point $y$ on $n-1$ of the planes, $2\le n\le4$, satisfies
$|y|^2\ge 2(n-1)/n$. Indeed, include the origin and use $x_j,a_j$
for these $n$ sites and their radii. Write
$|y-x_j|^2=|y|^2+\Delta_j$. For a neighbour $\Delta_j$ equals
$(a_j^2-1)H_j^2$ if $a_j\le1$ and $(a_j^2-1)R^2$ otherwise.
The centroid identity and separation give
\begin{align*}
 n|y|^2+\sum_j\Delta_j
 &\ge \frac1n\sum_{j<k}|x_j-x_k|^2\\
 &\ge \frac{2(n-1)}n\sum_j a_j^2+\frac2n\sum_{j<k}|a_j^2-a_k^2|.
\end{align*}
Keep the absolute differences with the origin. Relative to $2(n-1)$,
the contribution of a smaller radius is $2(n-2)(a_j^2-1)/n$,
and that of a larger one is $2(a_j^2-1)$. Each dominates $\Delta_j$.

\paragraph{Finite approximation.}
For $0<\lambda<1$ add finitely many tangent planes at radius $R$
so the resulting closed polytope lies inside the ball of radius
$R/\lambda$. Such normals exist by a finite cover of the sphere
by caps $\omega\cdot u>\lambda$. The polytope contains the unit ball.
Its faces of codimension $k=1,2,3$ have squared distance from the
origin at least $2k/(k+1)$, since a face in an added plane already
has distance at least $R$. Shrinking the polytope by $\lambda$ puts
it inside the strict weighted cell. Hence it suffices to bound its
volume below by $1/0.78$ and then let $\lambda\uparrow1$.

\newpage
\subsection*{An integral in place of a solid angle}
For each nested facet, edge and vertex let $p_1,p_2,p_3$ be their
respective closest points to the origin. The tetrahedra with these
vertices and $0$ cover the polytope up to null sets, with pairwise
intersections of volume zero for distinct flags. To see this, cone
the facets from the origin and cone each facet's edges from its
chosen point. Split each edge at its chosen point as well. The ray
from a chosen point through a relative interior point has a unique
last point in the face. Ambiguities on boundaries of the resulting
pieces occur on lower-dimensional cones. The argument allows a
chosen point on the relative boundary. Flat tetrahedra contribute
zero volume.

Projection onto a closed convex face gives
$p_i\cdot p_j\ge|p_i|^2\ge 2i/(i+1)$ for $j\ge i$.
A tetrahedron in this decomposition is parametrized by
\[
 y=r[(1-t)p_1+(t-u)p_2+up_3],\qquad 0\le u\le t\le1,\quad 0\le r\le1 .
\]
The Jacobian is $r^2|\det(p_1,p_2,p_3)|$. In the squared norm all
coefficients of the Gram matrix are nonnegative. Substitution of
the lower bounds gives $|y|^2\ge r^2(1+t^2/3+u^2/6)$.
Integrating in $r$ bounds the fraction within the unit ball by
\[
 2\int_0^1\!\int_0^t(1+t^2/3+u^2/6)^{-3/2}\dd u\dd t .
\]

For $F(x)=(1+x)^{-3/2}$ use the quartic $P$ interpolating $F$ at
zero and matching both value and derivative at $a=21/100$ and
$b=13/36$. The data are rational since $1+a=(11/10)^2$ and
$1+b=(7/6)^2$. The interpolation error is
$F^{(5)}(\xi)x(x-a)^2(x-b)^2/5!\le0$ on $[0,1/2]$.
In Lean, \code{LiSimplex.pointwise} instead checks the sign of
$(1+x)^3P(x)^2-1$ by polynomial factorization and $P(x)\ge0$.
For each power $x^k$ of $x=t^2/3+u^2/6$, its triangular mean is
\[
 \frac{1}{k+1}\sum_{l=0}^k
 \frac{\binom kl}{3^{k-l}6^l(2l+1)} .
\]
Thus the mean of $P$ is $715340388831268199953/917492768547137742960
<0.78$. Summing the volume bounds proves the cell estimate.

Return to physical site scales in the normalized coordinates. Put
$U_i=(D_i-X_i)/s_i\subset\overline B_R$. Since $z^{4/3}\ge1-\tfrac43(1-z)_+$
for $z\ge0$, taking $C_i=\int_{D_i} h^{4/3}\dd\nu$ gives
\[
 C_i\ge w_i\left(\nu(U_i)-\tfrac43\sqrt{\tfrac{27}{16}p(X_i)}\right).
\]
Here $\int_{B_R}|u|\dd\nu=27/16$ and the cutoff in $p$ leaves the
negative part unchanged. The formal proof in \code{LiCellIntegral}
uses a square completion with a free parameter for the same moment.
Using $\nu(U_i)\ge(1-3b_i)/0.78$ proves
\eqref{pack}.

\newpage
\sect{Overlap outside an ordinary Voronoi cell}
Consider one site $x=X_i$ and set $s=s_i$, $\delta=\delta(x)$,
$m=b_i-\delta$. If $m\le0$, \eqref{cap} follows from $L_i\ge0$.
Otherwise there is a nearest neighbour at distance $2s\beta$ with
$\beta=r_i/s<1$. In particular $e_x<3/4$, $Z_-^2<1/6$ and
$\delta=0.366 Z_++4e_x/9+2Z_-^2$, all errors evaluated at $x$.
The cell for this step is determined by ordinary distance. A
strictly closer competitor beats $\phi_i$ wherever $\phi_i>0$,
by monotonicity of the charge in the radius. The gradient of
$\phi_i$ vanishes almost everywhere on its zero set. Thus $L_i$
bounds one sixth of the residual gradient energy outside the ordinary
Voronoi cell, even though screening uses the cells $W_i$.

Take a direction $\omega$ making cosine $\xi>1-m$ with the
neighbour's direction. Since $b_i=(1-\beta^3)/3\le1-\beta$,
the ray crosses the bisector at $sr$ with $r=\beta/\xi<1$.
Put $h_0=(1-r^3)/3$. Then $h_0\ge b_i-(1-\xi)>\delta$.
In local coordinates use the nested balls tangent to the origin,
indexed by their volume $t$,
\[
 Q(t)=\int_{B_{t^{1/3}}(t^{1/3}\omega)}z_x(u)\dd\nu(u),
 \qquad p_0(t)=Q'(t).
\]
Integrating to radius $2a(\omega\cdot n)_+$ in direction $n$ gives
the first radial moment $6a^4/5$ of a tangent ball of radius $a$.
Cauchy--Schwarz on the balls of radii $r$ and $5/4$ gives
\begin{align*}
 Q(r^3)&\le r^3+\sqrt{6/5}\,r^2 Z_++e_x<1,\\
 Q((5/4)^3)&\ge(5/4)^3-\sqrt{6/5}\,(5/4)^2 Z_->1 .
\end{align*}
Indeed the first ball lies in $B_2$, where $e_x$ covers the omitted
upper tail. Use $\sqrt{6/5}/3<0.366$ and $h_0>\delta$.
The second lies in $B_{5/2}$, where the negative part is unchanged.

Differentiating the moving boundary gives
$p_0(t)=\int z_x\dd\lambda_t$, where $\lambda_t$ is the image of
$(1+\omega\cdot n)\dd n$ under $n\mapsto t^{1/3}(\omega+n)$
and $\dd n$ is uniform spherical probability. The factor comes from
normal velocity times surface area in units $\nu$. This probability
has first radial moment $8t^{1/3}/5\le2$ for $t\le(5/4)^3$.
Its integral in $t$ over this interval equals volume on the final
ball by the same differentiation applied to continuous test functions.
In Lean one first uses a positive lower cutoff and passes to zero by
monotone convergence. Cauchy--Schwarz yields
\begin{equation}\label{shell}
 \int_0^{(5/4)^3}(1-p_0(t))_+^2\dd t
 \le 2\int_0^{(5/4)^3}\!\int\frac{(1-z_x(u))_+^2}{|u|}
 \dd\lambda_t(u)\dd t\le 2Z_-^2 .
\end{equation}
Choose $R_0\in(r,5/4)$ with $Q(R_0^3)=1$. We next integrate the
radial energy only from the bisector to this stopping point.

\newpage
\subsection*{From radial energy to the fourth power}
Put $G(u)=g(Q(u^3))$ and $v=(1-Q(r^3))/3>0$.
The profile on the ray at distance $su$ is $G(u)/(su)$.
Expanding the derivative, using $G(R_0)=0$, gives
\[
 \int_r^{R_0}u^2\left|\left(\frac{G(u)}u\right)'\right|^2\dd u
 =\frac{G(r)^2}{r}+\int_r^{R_0}|G'(u)|^2\dd u .
\]
On $0<q<1$, $g''(q)=q^{-5/3}/3\ge1/3$ and $g(1)=g'(1)=0$.
Hence the boundary term is at least $9v^4/(4r)$. Write
$a(t)=(1-Q(t))/3$. Since $-g'(Q(t))\ge a(t)$, the integral term
is at least
\[
 3r^2\int_{r^3}^{R_0^3}a^2 p_0^2\dd t
 \ge \tfrac94r^2v^2(v-\tfrac32 Z_-^2).
\]
Indeed $p_0^2\ge\tfrac34p_0-\tfrac9{16}(1-p_0)_+^2$ by completing
a square. Use $\int a^2p_0\dd t=v^3$, $0\le a\le v$ and \eqref{shell}.

Put $w=v-\tfrac32Z_-^2$ and $Y=h_0-\delta>0$. The first mass
bound implies
\[
 w\ge h_0-0.366r^2Z_+-e_x/3-\tfrac32Z_-^2
 \ge h_0-\max(r^2,3/4)\delta\ge Y .
\]
Thus the radial energy is at least $\tfrac94(r^2w^3+w^4/r)$.
For $r^2\ge3/4$ the first term alone gives $27Y^3/16$.
Otherwise $w\ge(h_0+3Y)/4$ gives $w^4\ge h_0Y^3$ by the
arithmetic--geometric mean inequality. Since
$r^2+h_0/r=(2r^2+1/r)/3\ge2^{-1/3}>3/4$, the same bound follows.

Dropping the angular derivatives and using $Y\ge m-1+\xi$ gives
\[
 s_i L_i\ge \frac14\int_{1-m}^1\frac{27}{16}
 (m-1+\xi)^3\dd\xi=\frac{27}{256}m^4 .
\]
The factor $1/4$ is the product of $3/6$ from normalized radial
volume and the energy coefficient, and $1/2$ from the cosine law.
The scale $s_i$ cancels because the gradient scales as $s_i^{-2}$
and volume as $s_i^3$. This proves \eqref{cap} and completes
Proposition~\ref{three}.

This part of the argument follows \cite[Lemma 6]{Li}. The initial
formal reduction assumed an angular integral estimate.
The proof of \code{YongLi.overlap\_unconditional} supplies that
step, including the moving-ball moments and the
comparison with P\'alsson's loss. For $N=1$ one has $b_i=0$ and
the entire positive-margin argument is unnecessary.

\newpage
\sect{Proof of the two bounds}\label{finish}
\begin{proof}[Proof of Theorem~\ref{li} and Corollary~\ref{ref}]
Set $\kappa=0.78$, $T=38.3$ and $a_0=\kappa^2/(12T)$.
We use two scalar inequalities,
\begin{equation}\label{tangents}
 \frac{\kappa}{3}\sqrt{3p}\le Tp+a_0\quad(p\ge0),\qquad
 u\le0.025+64000\,\frac{27}{256}u^4\quad(u\ge0).
\end{equation}
The first is the square $(T\sqrt{3p}-\kappa/2)^2\ge0$.
The second follows by expanding
$(30u-1)^2((30u+1)^2+2)\ge0$. Apply it to
$u=(b_i-\delta(X_i))_+$ and use \eqref{cap} to obtain
$b_i\le\delta(X_i)+0.025+64000s_i L_i$.
Rearrange \eqref{pack} using $(1-\kappa)/3=11/150$. Together
the inequalities give
\begin{align*}
 (11/150-0.025-a_0)w_i
 &\le w_i\big(\delta(X_i)+T p(X_i)\big)\\
 &\quad+64000L_i+\tfrac{\kappa}{3}(C_i-w_i).
\end{align*}
Sum in $i$ and use $\sum_i C_i\le I$. The marginal identity
gives $\E\sum_i w_i=I$ and, for every nonnegative measurable $F$,
$\E\sum_i w_i F(X_i)=\int h^{4/3}F\dd\nu$.
Taking expectations, then using \eqref{density}, yields
\begin{align*}
 (11/150-0.025-a_0)I
 &\le0.008 I+(A+TV(5/4))j+64000(k+\E\sum_i L_i)\\
 &\le0.008 I+64000(\mathcal R+\E\sum_i L_i).
\end{align*}
Indeed, direct rational substitution gives
\[
 A+TV(5/4)=\frac{21019443061323357}{328478720000}<64000,\qquad
 \frac{11}{150}-0.033-a_0-64000d_*=\frac{113}{71812500}>0 .
\]
Thus \eqref{screen} proves $c(D-V_{\rm ee})\le(0.9-d)I$ for
$d=d_*$ and for $d=6/10^7$.

Apply P\'alsson's closure theorem \cite{Archive} to pass from regular
states to arbitrary states with finite $I$ and finite repulsion.
The result in physical units has coefficient $(0.9-d)/c=C(d)$.
The proof uses the finite-energy predicate in the archive, where
sites are almost surely distinct and the marginal identity holds for
integrable test functions. Both properties follow from our hypotheses
when the right side is finite. If either term on the right is infinite
the extended inequality is immediate. The zero-particle law has
$\rho=0$ almost everywhere. Finally, cubing each positive decimal
endpoint and using an upper bound for $\pi$ proves the strict
comparisons, including the stated inequalities for the infimum.
\end{proof}

\newpage
\sect{What Li's averaged estimate already gives}\label{averaged}
The improvement in the coefficient has a short proof independent
of the decision to apply \eqref{tangents} at each site. We give the
calculation to separate the effect of rounding from the effect of
the changed tangent. Here $v,t,\ell$ denote Li's normalized variance
cost, tail cost and overlap cost, respectively. His overlap retains
only the exterior gradient contribution. Put $x=(256\ell/27)^{1/4}$.
The first display of \cite[\S6, p.~9]{Li} gives
\begin{equation}\label{unrounded}
 \frac{11}{150}\le0.008+Av+64000t+
 \kappa\sqrt{V(5/4)v/3}+x .
\end{equation}

First consider the next line of the same display. It replaces $A$
by $56200$ and the entire square-root term by $6.5\sqrt v$.
With Li's chosen tangent point, $(\sqrt v-0.00045)^2\ge0$ gives
\[
 6.5\sqrt v\le0.0014625+\tfrac{65000}{9}v .
\]
The second inequality of \eqref{tangents} gives $x\le0.025+64000\ell$.
Since $56200+65000/9<64000$ and $v\ge0$, one obtains
\[
 v+t+\ell\ge
 \frac{11/150-0.008-0.0014625-0.025}{64000}
 =\frac{9329}{15360000000}=d_0 .
\]
Thus Li's stated decrement $6/10^7$ already leaves room for an
increase with exactly his rounded estimates. In fact
\[
 0.7743<\frac{d_0-6/10^7}{d_*-6/10^7}<0.7744 .
\]

Now return to \eqref{unrounded}. With $p=V(5/4)v$ the first
inequality of \eqref{tangents} bounds the square-root term by
$38.3 V(5/4)v+a_0$. The two rational comparisons in
Section~\ref{finish} then give $v+t+\ell>d_*$. This uses the exact
value of $\eta$ and a different tangent for the square root.
The fourth-root bound is unchanged. The resulting decrease in the
physical coefficient relative to Li's stated theorem is
\[
 C(6/10^7)-C(d_*)=\frac{95}{10^{10}}(4\pi/3)^{1/3}
 \simeq 1.53139\times10^{-8}.
\]

The separate Lean declarations \code{AfterAveraging.rounded} and
\code{AfterAveraging.averaged} take the respective scalar inequalities
as hypotheses, along with $v\ge0$ and $x^4=256\ell/27$.
The intervening ratio is \code{AfterAveraging.share\_of\_gain}.
The proof in Sections~\ref{assembly}--\ref{finish} supplies its own
analytic estimates and uses none of these three declarations.

\newpage
\sect{Formal proof and attribution}
The formal result proves the bound by the argument given here.
It does not certify each inference in Li's preprint. The principal
declarations are listed below. Unqualified names in the table lie in
the namespace \code{YongLi}.
\begin{center}
\small
\begin{tabular}{@{}p{0.405\linewidth}p{0.56\linewidth}@{}}
\toprule
Declaration & Scope\\
\midrule
\code{screen}, \code{retained} & Screening and the retained charge interval\\
\code{LiVariance.scalar}, \code{LiVariance.layer} & Two-charge and integrated layer comparisons\\
\code{jensen\_bound}, \code{oscillation\_cost} & Jensen splitting and directed oscillations\\
\code{excess\_point}, \code{analytic} & Excess mass and integrated density estimates\\
\code{LiSimplex.fraction}, \code{poly\_volume} & Simplex fraction and sum over flags\\
\code{packing\_of\_cells} & Weighted packing inequality \eqref{pack}\\
\code{overlap\_unconditional} & Tangent-ball overlap inequality \eqref{cap}\\
\code{estimates} & All analytic inputs to the reduction\\
\code{averaged}, \code{smooth\_of\_estimates} & Integration against a regular law\\
\code{li\_original}, \code{unconditional} & Finite-energy bounds and refined infimum\\
\code{classical\_of\_estimates estimates} & Extended law at $C(d_*)$\\
\code{lieb\_oxford} & Extended law at $1.450791776106$\\
\bottomrule
\end{tabular}
\end{center}

The proof uses Lean 4.33.1 and
\href{https://github.com/leanprover-community/mathlib4/tree/0df444a360eaa60ab8c11dca51a86af692955474}{Mathlib revision \code{0df444a360ea}}.
The verification archive~\cite{KolliLean} records the build, source hashes,
916 axiom reports and the kernel replay.
Its 256 modules comprise 121 for Li's argument, one for
Section~\ref{averaged}, 60 ported from P\'alsson's archive
\cite{Archive} and 74 from our Neumann development. The latter
include the two-point theorem and an earlier global bound.
The endpoint test
\code{CheckEndpoint.lean} writes out the extended inequality with
the exact coefficient. The environment audit counts 5,584
declarations. Starting from Mathlib, the kernel replays 5,582.
It skips only two compiler-generated recursion helpers for Gaussian
derivatives and grid summation and checks both logical definitions.
The permitted axioms are \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. The auxiliary Python computations replicate
finite arithmetic and supply no proof assumptions.

\paragraph{Credit and modifications.}
The question arose from the
\href{https://lefttosolve.com/physics/p/lieb-oxford-inequality-optimal-constant}{Left to Solve problem}
and a comparison of
proposal \#294890
by \code{mk1over137-source} with Li's Theorem~1. The
earlier proposal
used a two-point Neumann potential. The argument here uses Li's
variance, oscillation, packing and overlap estimates. We adapt
\cite{Li} under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Changes include the Lean proofs, cutoff measures, alternate scalar
and simplex calculations and the numerical refinement. P\'alsson's
screening and closure code and the radial calculation adapted from
his archive carry the Apache 2.0 license. The modifications are our
responsibility.

\newpage
\section*{\color{ink}Use of AI}
Li's disclosure \cite{Li} credits Yong Li with proposing the direction
and requesting review, and ChatGPT/Codex with the argument, checks
and manuscript. The preprint claims no formal verification.

For the present work, OpenAI Codex assisted with the literature search and comparison of
sources, developed the adapted derivations, wrote the new Lean
proofs and verification scripts, ported dependencies, performed
computations and drafted this manuscript under Mohan Kolli's direction.
The kernel checks concern the formal statements. They do not establish
priority, validate the historical comparison or certify that this
exposition reproduces every detail of the formal proofs.

\medskip
\noindent{\small \textcopyright~2026 Mohan Kolli. This paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}